\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rk}{rk}

\newcommand{\OO}{\mathcal O}

\newcommand{\stHom}{\underline{\Hom}}
\newcommand{\stEnd}{\underline{\End}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\lin}{\mathrm{lin}}
\title[Stable orthogonality for integral lattices]{A sharp bound for stably orthogonal families of integral $p$-group lattices}
\hypersetup{pdftitle={A sharp bound for stably orthogonal families of integral p-group lattices},pdfauthor={Y. T. Miah}}
\author{Y. T. Miah}
\date{24 December 2026}
\subjclass[2020]{20C11, 20C15, 20C20}
\keywords{Integral lattice, stable morphism, endotrivial lattice, generalized character, relative projectivity}
\begin{document}
\begin{abstract}
Over a complete splitting discrete valuation ring of mixed
characteristic, how large can a stably orthogonal family of lattices
for a nontrivial finite $p$-group $D$ be? For lattices of rank prime
to $p$ with scalar-generated integral stable endomorphisms, the
answer is $|D/D'|$. Linear character lattices attain the bound,
and every member of any such family is endotrivial. An integral norm
estimate forces each ordinary character to have least possible distance
from the regular-character line. Projection onto the linear characters
then separates the members of the family. We also determine the
equality cases for virtual characters, including a dyadic alternative
that does not by itself assert the existence of a lattice. A relative
bound holds when all allowed factorizations are supported in one
proper subgroup.
\end{abstract}
\maketitle
\section{Introduction}

Let a finite $p$-group act on a free module of rank one over a splitting
discrete valuation ring. Different linear characters give lattices
with no maps between them: a nonzero map would still be nonzero over
the fraction field. Each has only scalar endomorphisms. This gives a
family of $|D/D'|$ lattices before one even passes to stable maps.

Allowing maps that factor through projectives might seem to permit a
larger family. We prove that it does not if each rank is prime to $p$
and the integral stable endomorphisms are generated by scalars.
Reduction to a field is not a sufficient test. All of the distinct
rank-one examples above reduce to the same one-dimensional module.

Throughout, $D$ is a nontrivial finite $p$-group, $q=|D|$, and $\ell=|D/D'|$. Let $\OO$ be a complete discrete valuation ring with uniformizer $\pi$, fraction field $K$ of characteristic zero, and residue field $k$ of characteristic $p$. We assume that $K$ splits $D$ and its subgroups. A \emph{lattice} means a finitely generated $\OO D$-module that is free over $\OO$. Its rank is its $\OO$-rank. A rank prime to $p$ is consequently a unit of $\OO$.

Write $\stHom_D(X,Y)$ for $\Hom_{\OO D}(X,Y)$ modulo maps factoring through projective $\OO D$-lattices, and put $\stEnd_D(X)=\stHom_D(X,X)$. The assertion that stable endomorphisms are \emph{scalar-generated} means that the natural map
\[
\OO\longrightarrow\stEnd_D(X),\qquad a\longmapsto a\id_X,
\]
is surjective. This is a statement over $\OO$, not a statement that a residue-field endomorphism algebra is one-dimensional.

\begin{theorem}[Integral family bound]\label{thm:absolute}
Let $(X_i)_{i\in I}$ be a family of $\OO D$-lattices of rank prime to $p$. Suppose that $\stEnd_D(X_i)$ is scalar-generated for every $i$, and that
\[
\stHom_D(X_i,X_j)=0\qquad(i\ne j).
\]
Then $|I|\le\ell$, and the $\ell$ linear character lattices attain the bound. Moreover, for each $i$ there is an isomorphism of $\OO D$-lattices, with conjugation on the endomorphism lattice,
\[
\End_{\OO}(X_i)\cong\OO\oplus F_i,
\]
where $F_i$ is free over $\OO D$. Thus each $X_i$ is endotrivial.

If $\ell>2$ and $|I|>2$, there are a common sign $\varepsilon\in\{1,-1\}$, distinct linear characters $\lambda_i$, and integers $a_i$ such that the linear part of the ordinary character $\chi_i$ of $X_i$ is
\[
(\chi_i)_{\lin}=a_i\rho_{D/D'}+\varepsilon\lambda_i.
\]
Here and below the regular character of $D/D'$ is inflated to $D$.
\end{theorem}

No indecomposability assumption is imposed. The endotriviality assertion is a conclusion about the entire endomorphism lattice. In particular, the theorem does not identify every maximal family with the family of one-dimensional lattices.

For an integral virtual character $\chi$ of degree $r$, set
\[
v_\chi=\chi-\frac rq\rho_D,
\]
where $\rho_D$ is the regular character. We use the real inner product space with the ordinary irreducible characters as an orthonormal basis. Thus integral virtual characters are precisely its integral coefficient vectors.

\begin{theorem}[Projected character norm]\label{thm:virtual}
For every integral virtual character $\chi$ of $D$ whose degree $r$ is prime to $p$,
\[
\|v_\chi\|^2\ge1-\frac1q.
\]
Equality holds precisely for the following characters, up to an integral multiple of $\rho_D$ and an overall sign:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a linear character $\lambda$;
\item when $p=2$, $D$ is nonabelian, and $\ell=4$, a character of the form
\[
\lambda+\frac{\rho_D-\rho_{D/D'}}2,
\]
where $\lambda$ is linear.
\end{enumerate}
This is a classification in the lattice of integral virtual characters; it asserts no realization of every listed character by an endotrivial $\OO D$-lattice.
\end{theorem}

The lower bound and its equality conditions are proved by an integer-variance argument in central character sectors. For an actual lattice in Theorem~\ref{thm:absolute}, an integral norm estimate supplies the reverse bound. Equality then forces a free trace-zero endomorphism lattice and a single distinguished linear character. The geometry of these distinguished characters gives the family bound.

There is a relative version. For a subgroup $Q\le D$, let $\stHom_{D,Q}(X,Y)$ denote morphisms modulo maps through relatively $Q$-projective lattices: these are direct summands of finite sums of lattices induced from $Q$.

\begin{theorem}[One proper subgroup]\label{thm:relative}
Let $Q$ be a maximal subgroup of $D$. Suppose that $(X_i)_{i\in I}$ have rank prime to $p$, that all $\stEnd_{D,Q}(X_i)$ are scalar-generated, and that
\[
\stHom_{D,Q}(X_i,X_j)=0\qquad(i\ne j).
\]
Then $|I|\le\ell$, again with equality attained by the linear character lattices. For every $i$, the quotient group $D/Q$ acts by conjugation on $\End_{\OO Q}(X_i)$, and
\[
\End_{\OO Q}(X_i)\cong\OO\oplus F_i^{\mathrm{rel}}
\]
as $\OO[D/Q]$-lattices, with $F_i^{\mathrm{rel}}$ free.

The family bound also holds when the ideal of error maps is generated by relative projectives for a nonempty collection of subgroups all contained in one fixed proper subgroup of $D$.
\end{theorem}

The containment hypothesis concerns the whole family of error
subgroups: one maximal subgroup must contain them all. Enlarging
that common subgroup enlarges the factorization ideal, so vanishing
and scalar generation descend to the resulting quotient. The displayed endomorphism decomposition concerns $Q$-equivariant endomorphisms. It does not replace $\End_{\OO Q}(X_i)$ by $\End_{\OO}(X_i)$.

\subsection{Relation to previous work}

The unit-rank scalar condition can be expressed in terms of trace-zero endomorphisms. In the relative setting this is Kn\"orr's index condition; see Kn\"orr~\cite{Knorr1989} and the formulation in Geline~\cite[p.~541]{Geline2022}. We give the precise equivalence in Lemma~\ref{lem:tracezero}. Geline's Theorem~1.2 studies a related criterion under the additional assumptions that the group is elementary abelian, the Kn\"orr lattice is cyclically generated, and its character is rational-valued. Relative endotrivial modules over fields are developed by Lassueur~\cite{Lassueur2011}. The integral family count here involves information that reduction may lose: distinct linear $\OO$-characters of a $p$-group all reduce to the
trivial character over $k$. There is a precise parallel for
endo-permutation lattices. Under the roots-of-unity hypothesis of
Lassueur and Th\'evenaz, the kernel of reduction on Dade groups is
the group of one-dimensional integral lattices
\cite[Lemma~2.1]{LassueurThevenaz2019}. That result identifies the
rank-one classes lost under reduction. It does not bound the size
of a family defined by pairwise vanishing stable morphisms.

Over a field of characteristic $p$, the analogous conclusions take a
different form. Carlson \cite[Theorem~1]{Carlson1998} characterizes
endotrivial $kD$-modules by having stable endomorphism ring $k$.
Moreover two such modules cannot have vanishing stable morphism
spaces in both directions; see Linckelmann \cite[proofs of
Lemma~4.5 and Theorem~4.4]{Linckelmann2024}. Thus the corresponding
field maximum is one, not $|D/D'|$. The rank-one integral examples
already explain why the field result cannot be applied by reduction.

The projected norm is not new. Robinson's work on generalized
characters of $p$-groups \cite{Robinson2005} studies the minimum
of $q\langle\chi,\chi\rangle-\chi(1)^2=q\|v_\chi\|^2$ over
integral virtual characters outside $\mathbb Z\rho_D$. This
unrestricted minimum is $q-d_{\max}^2$, where $d_{\max}$ is the
largest irreducible character degree; see also
\cite[p.~323]{Robinson2010} for the quotient inner product and the
nilpotent-group formula. For abelian $D$ this already gives the
numerical lower bound $q-1$. For nonabelian $D$, the restriction to
degrees prime to $p$ in Theorem~\ref{thm:virtual} gives a different
minimum, $q-1$. Neither unrestricted minimization nor its abelian
special case gives the integral family bound on its own.

The virtual equality problem has substantial overlap with the theory of generalized characters taking roots of unity as values. Proposition~\ref{prop:roots} identifies the projected minimum with that condition away from the identity. Robinson's Theorem~2.3 \cite{Robinson2011} gives the signed-linear conclusion, modulo the regular character, for odd $p$ and for $2$-groups without a cyclic subgroup of index two. For abelian groups his Theorem~2.1 proves it without this exception, by the same pairwise-difference identity that appears in Lemma~\ref{lem:variance} below; see also Navarro--Robinson \cite[Lemma~2.4]{NavarroRobinson2012}. These comparisons cover a large part of Theorem~\ref{thm:virtual}. The nonabelian exceptional groups with $|D:D'|=4$ are precisely
the dihedral, generalized quaternion and semidihedral $2$-groups
(Taussky's theorem; see \cite[Theorem~6.1 and its footnote]{Berkovich2005}).
Realization is a different issue: already for $Q_8$ the existence
of a three-dimensional endotrivial residue-field module depends
on whether the field contains a primitive cube root of unity
\cite[Remark~5.1 and Proposition~5.2]{BleherChinburgSoto2019}.
The proofs below provide a uniform derivation and the full central-sector equality calculation; no claim of priority is made for the virtual classification or for the integral family bounds.

\section{Two elementary tools}

We first record the ordinary-character and modular-module facts used in both the absolute and the relative arguments. Ordinary characters may be calculated over a splitting field of characteristic zero, or identified with complex characters. For two lattices $X,Y$ of characters $\chi_X,\chi_Y$, semisimplicity over $K$ gives
\begin{equation}\label{eq:homrank}
\rk_{\OO}\Hom_{\OO D}(X,Y)=\langle\chi_X,\chi_Y\rangle_D.
\end{equation}
Indeed scalar extension of the integral Hom lattice is the corresponding $K D$-Hom space: any rational equivariant map becomes integral after multiplication by a nonzero element of $\OO$.

\begin{lemma}[Clifford fibres over an index-$p$ subgroup]\label{lem:clifford}
Let $Q$ be a maximal subgroup of the $p$-group $D$. Then $Q$ is normal and $D/Q$ has order $p$. The irreducible characters of $D$ are obtained as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A $D$-orbit of size $p$ in $\Irr(Q)$ gives one irreducible induced character. Its restriction to $Q$ is the sum of the $p$ characters in that orbit.
\item A $D$-invariant $\theta\in\Irr(Q)$ extends to $D$. Its $p$ extensions are obtained by multiplying one extension by the $p$ linear characters of $D/Q$. These are exactly the irreducibles above $\theta$.
\end{enumerate}
In particular, every irreducible character of a finite $p$-group has degree a power of $p$.
\end{lemma}
\begin{proof}
Every proper subgroup $H$ of a finite $p$-group is properly contained in its normalizer. To see this, if the center is not contained in $H$, a central element outside $H$ suffices. Otherwise choose a central subgroup of order $p$ inside $H$ and apply induction in the quotient; the normalizer there lifts to the normalizer of $H$. Applied to a maximal subgroup $Q$, this gives $N_D(Q)=D$. The quotient $D/Q$ has no nontrivial proper subgroup, so its order is $p$.

If the orbit of $\theta$ has size $p$, restriction of $\Ind_Q^D\theta$ is the sum of its conjugates. Frobenius reciprocity therefore gives
\[
\big\langle\Ind_Q^D\theta,\Ind_Q^D\theta\big\rangle_D=1,
\]
so the induced character is irreducible.

Now suppose that $\theta$ is invariant. We may prove extension over an algebraically closed field of characteristic zero. Let $T:Q\to\operatorname{GL}(V)$ afford $\theta$, choose $t\in D$ mapping to a generator of $D/Q$, and choose an intertwiner $A$ satisfying
\[
A T(x)A^{-1}=T(txt^{-1})\qquad(x\in Q).
\]
Since $t$ commutes with $t^p\in Q$, the same identity shows that $A$ commutes with $T(t^p)$. The operator $T(t^p)^{-1}A^p$ commutes with $T(Q)$, hence is a scalar by Schur's lemma. Multiplying $A$ by a suitable scalar makes $A^p=T(t^p)$. Sending $t$ to this corrected operator extends $T$ to $D$.

The $p$ scalar choices differ by $p$th roots of unity. The resulting extensions are distinct: an isomorphism between two of them would commute with $T(Q)$ and hence be scalar, forcing equality of the operators assigned to $t$. Each occurs once in $\Ind_Q^D\theta$ by reciprocity, and their degrees sum to $p\theta(1)$, the degree of that induction. They therefore exhaust it. Every irreducible of $D$ occurs above some irreducible of $Q$, so the list is complete.

Induction on the group order now proves the final assertion. At each step an irreducible degree is either unchanged from $Q$ or multiplied by $p$.
\end{proof}

For a $kD$-module $M$, write $N_D=\sum_{g\in D}g$ for the norm operator. The following elementary bound measures how much of $M$ can be detected by the norm.

\begin{lemma}[Norm rank]\label{lem:normrank}
For every finite-dimensional $kD$-module $M$,
\[
\dim_k N_D M\le\frac{\dim_k M}{q}.
\]
If equality holds, $M$ is free over $kD$.
\end{lemma}
\begin{proof}
The augmentation ideal of $kD$ is nilpotent. One proof is induction on $|D|$: choose a central element $z$ of order $p$, note that $(z-1)^p=0$, and apply induction to the quotient algebra $k[D/\langle z\rangle]$. Thus $kD$ is local with residue field $k$, and every nonzero submodule of a finite-dimensional module has a nonzero vector annihilated by the augmentation ideal. This is its socle, or fixed subspace.

In the regular module the fixed vectors are precisely the multiples of $N_D$: equality under all left translations makes every group-basis coefficient the same. Choose $m_1,\ldots,m_s\in M$ whose norm images form a basis of $N_D M$. The homomorphism
\[
(kD)^s\longrightarrow M,\qquad(a_1,\ldots,a_s)\longmapsto\sum_j a_jm_j
\]
is injective on the socle, because the images of its regular norm vectors are independent. A nonzero kernel would meet the socle, so the map is injective. Hence $sq\le\dim_k M$. If equality holds, the injection is an isomorphism.
\end{proof}

We will also use the integral lifting consequence. If a lattice $L$ has free reduction $L/\pi L$ over $kD$, lift a free basis to $L$. The resulting map $(\OO D)^s\to L$ is surjective by Nakayama's lemma and has equal $\OO$-rank on both sides, hence is an isomorphism. When $L$ is a specified direct summand, the generators must be lifted inside that summand.

Projective $\OO D$-lattices are free. For completeness, the ideal generated by $\pi$ and the augmentation ideal is the unique maximal ideal of $\OO D$: modulo $\pi$ this follows from the preceding nilpotence argument, and invertibility lifts by completeness. A finite projective module over this local ring is free by lifting a basis modulo the maximal ideal and splitting the resulting surjection. This also explains why factorizations through free lattices suffice in the absolute stable category.

\section{Integral norms and stable morphisms}

For lattices $X,Y$, let $D$ act on $E=\Hom_{\OO}(X,Y)$ by
\[
(g\cdot f)(x)=g f(g^{-1}x).
\]
Its fixed lattice is $H=\Hom_{\OO D}(X,Y)$, and its norm is
\[
N_D(f)=\sum_{g\in D}g\cdot f.
\]

\begin{lemma}[Projective factorizations]\label{lem:transfer}
The submodule of $H$ consisting of maps through projective lattices is exactly $N_D(E)$. The reduction of this image inside $E/\pi E$ is the image of the norm on $E/\pi E$.
\end{lemma}
\begin{proof}
For any $f\in E$, the norm factors as
\[
X\longrightarrow\OO D\otimes_{\OO}X\longrightarrow Y,
\]
where the maps are
\[
x\longmapsto\sum_{g\in D}g\otimes g^{-1}x,
\qquad
 g\otimes x\longmapsto g f(x).
\]
The middle lattice is free, with $D$ acting on its first factor. Both maps are $D$-equivariant.

Conversely, consider a factorization $X\xrightarrow{\alpha}\OO D\xrightarrow{\beta}Y$. Let $u:X\to\OO$ be the coefficient of $1$ in $\alpha(x)$, and set $y=\beta(1)$. Equivariance forces
\[
\alpha(x)=\sum_{g\in D}u(g^{-1}x)g.
\]
Thus $\beta\alpha=N_D(f)$ for $f(x)=u(x)y$. A factorization through a finite free lattice is a sum of such maps, and a projective factorization is a free factorization after including and projecting a direct summand. This proves the first assertion. Reduction commutes with the displayed sum defining the norm, which proves the second.
\end{proof}

One should distinguish the reduction of the integral fixed lattice
from all fixed vectors of the reduced module. Only the former enters
the following rank estimate. The fixed lattice $H$ is saturated in $E$: if $\pi f$ is fixed, torsion-freeness implies that $f$ is fixed. Consequently $H/\pi H$ embeds in $E/\pi E$ and has dimension $\rk_{\OO}H$. We always reduce norm images inside this ambient reduction. No identification of $H/\pi H$ with the full fixed space $(E/\pi E)^D$ is needed.

\begin{lemma}[Scalar quotient and character inequalities]\label{lem:stablebounds}
Let $X$ have rank $r$ prime to $p$ and scalar-generated $\stEnd_D(X)$. Then the scalar map induces
\[
\stEnd_D(X)\cong\OO/q\OO.
\]
If $(X_i)$ satisfies the hypotheses of Theorem~\ref{thm:absolute}, then
\begin{equation}\label{eq:stablebounds}
\|v_{\chi_i}\|^2\le1-\frac1q,
\qquad
\langle v_{\chi_i},v_{\chi_j}\rangle\le0\quad(i\ne j).
\end{equation}
\end{lemma}
\begin{proof}
The ordinary trace of $N_D(f)$ on $X$ is $q\Tr(f)$, because trace is unchanged by conjugation. If $a\id_X$ is such a norm, then $ar\in q\OO$, and the unit condition on $r$ gives $a\in q\OO$. Conversely $q\id_X=N_D(\id_X)$. Surjectivity of the scalar map therefore identifies its kernel exactly.

Write $r_i=\rk_{\OO}X_i$ and $h_{ij}=\rk_{\OO}\Hom_{\OO D}(X_i,X_j)$. For $i\ne j$, vanishing of the stable Hom says that the norm image is all integral equivariant Hom. By saturation its image after reduction has dimension $h_{ij}$. Lemma~\ref{lem:normrank}, applied to $\Hom_{\OO}(X_i,X_j)/\pi$, gives
\[
h_{ij}\le\frac{r_ir_j}{q}.
\]
On the diagonal, scalar generation means that the norm image has codimension at most one in the reduced integral fixed lattice. Hence
\[
h_{ii}-1\le\frac{r_i^2}{q}.
\]
Since $\langle\rho_D,\chi_i\rangle=r_i$ and $\|\rho_D\|^2=q$, equation~\eqref{eq:homrank} gives
\begin{equation}\label{eq:projectedHom}
\langle v_{\chi_i},v_{\chi_j}\rangle
=h_{ij}-\frac{r_ir_j}{q}.
\end{equation}
This proves the cross inequality and the preliminary diagonal bound $\|v_{\chi_i}\|^2\le1$.

For the necessary sharper diagonal bound, multiply by $q$. The integer $q h_{ii}-r_i^2$ is at most $q$, but is not divisible by $q$, since $r_i$ is prime to $p$. It is therefore at most $q-1$. Dividing by $q$ gives~\eqref{eq:stablebounds}.
\end{proof}

The cross inequality uses vanishing of the complete integral stable morphism group. Killing only a selected torsion layer would not imply that the norm image has the full integral fixed rank.

\section{Distance from the regular-character line}

Lemma~\ref{lem:stablebounds} bounds the projected norm from above
using lattice maps. We now bound it from below without using a
lattice at all. Proposition~\ref{prop:roots} also proves the numerical
lower bound by averaging character values. The induction here gives
more: it identifies the coordinate of a linear character that survives
projection. We need that coordinate to compare two different lattices.

\begin{lemma}[Integer variance]\label{lem:variance}
Let $n\ge2$ and let $b_1,\ldots,b_n$ be integers that are not all equal. With $\overline b=n^{-1}\sum_j b_j$,
\[
\sum_{j=1}^n(b_j-\overline b)^2\ge1-\frac1n.
\]
Equality holds if and only if the tuple is constant except for one coordinate that differs by $1$ or $-1$.
\end{lemma}
\begin{proof}
Expansion gives
\[
\sum_j(b_j-\overline b)^2
=\frac1n\sum_{i<j}(b_i-b_j)^2.
\]
Suppose that the minimum entry occurs $a$ times, where $1\le a\le n-1$. There are $a(n-a)\ge n-1$ pairs joining a minimum entry to a larger one, and each contributes at least one. This proves the inequality. Equality forces $a=1$ or $a=n-1$, every larger entry to be one greater than the minimum, and no additional unequal pairs. Thus exactly one coordinate differs from the others by one. The converse follows by direct substitution. When $n=2$, the same tuple may have both sign descriptions after changing the distinguished coordinate.
\end{proof}

\begin{proposition}[The lower bound and linear projection]\label{prop:lower}
Let $\chi$ be an integral virtual character of $D$, of degree $r$ prime to $p$. Then
\[
\left\|\chi-\frac rq\rho_D\right\|^2\ge1-\frac1q.
\]
If equality holds, the linear part of $\chi$ is
\begin{equation}\label{eq:linearspike}
\chi_{\lin}=a\rho_{D/D'}+\varepsilon\lambda
\end{equation}
for an integer $a$, a sign $\varepsilon$, and a linear character $\lambda$.
\end{proposition}
\begin{proof}
We use induction on $q$, keeping the equality conditions. If $D$ is abelian, its $q$ irreducibles are linear. Their integral multiplicities have sum $r$, so they cannot all be equal: otherwise $q$, and hence $p$, would divide $r$. The required norm is the variance of these multiplicities. Lemma~\ref{lem:variance} proves the bound and~\eqref{eq:linearspike}.

Suppose that $D$ is nonabelian. There is a subgroup
\[
Z\le Z(D)\cap D',\qquad |Z|=p.
\]
Indeed the class equation for the conjugation action of $D$ on its nontrivial normal subgroup $D'$ shows that $|Z(D)\cap D'|$ is divisible by $p$; Cauchy's theorem supplies $Z$. Put $q'=q/p$.

Each irreducible $\psi$ of $D$ restricts to $Z$ as $\psi(1)\theta$ for a unique $\theta\in\Irr(Z)$. Partition the irreducibles into these central-character sectors. The part of $\rho_D$ in the $\theta$-sector is
\[
d_\theta=\sum_{\psi\text{ in the }\theta\text{-sector}}\psi(1)\psi
=\Ind_Z^D\theta.
\]
Its degree and squared norm are both $q'$. For example, the induced character vanishes off $Z$ and takes value $q'\theta(z)$ on $Z$, so its squared norm is $p(q')^2/q=q'$.

Let $\chi_\theta$ be the corresponding sector of $\chi$, and let $r_\theta=\chi_\theta(1)$. Then
\[
\langle\chi_\theta,d_\theta\rangle=r_\theta,
\qquad \sum_\theta r_\theta=r.
\]
Orthogonal projection first within each sector and then along the sector regular vectors gives the exact identity
\begin{equation}\label{eq:sectorvariance}
\left\|\chi-\frac rq\rho_D\right\|^2
=
\sum_{\theta\in\Irr(Z)}
\left\|\chi_\theta-\frac{r_\theta}{q'}d_\theta\right\|^2
+\frac1{q'}\sum_{\theta\in\Irr(Z)}(r_\theta-r/p)^2.
\end{equation}
To see the coefficient of the last term, subtract $\frac{r_\theta}{q'}d_\theta$ within the sector. The remaining coefficient along $d_\theta$ is $(r_\theta-r/p)/q'$, and $\|d_\theta\|^2=q'$.

Every linear character is trivial on $Z\le D'$. Thus the nontrivial sectors contain only nonlinear irreducibles, whose degrees are divisible by $p$ by Lemma~\ref{lem:clifford}. Consequently $p\mid r_\theta$ for $\theta\ne1$, while $r_1$ is prime to $p$. The trivial sector is the character space of $D/Z$, and induction gives
\[
\left\|\chi_1-\frac{r_1}{q'}d_1\right\|^2\ge1-\frac1{q'}.
\]
The $p$ integers $r_\theta$ are not all equal. Lemma~\ref{lem:variance} supplies
\[
\sum_\theta(r_\theta-r/p)^2\ge1-\frac1p.
\]
All remaining squared norms in~\eqref{eq:sectorvariance} are nonnegative. Adding the two bounds yields
\[
1-\frac1{q'}+\frac1{q'}\left(1-\frac1p\right)=1-\frac1q.
\]

If equality holds, the trivial-sector character attains equality for $D/Z$, and every nontrivial sector satisfies
\begin{equation}\label{eq:sectorproportional}
\chi_\theta=\frac{r_\theta}{q'}d_\theta\qquad(\theta\ne1).
\end{equation}
Equality also holds in the variance of the sector degrees. The abelianization of $D/Z$ is $D/D'$, because $Z\le D'$. Repeating the trivial-sector step therefore ends at the same abelianization and leaves its linear multiplicities unchanged. The abelian equality case gives~\eqref{eq:linearspike}.
\end{proof}

Combining Proposition~\ref{prop:lower} with Lemma~\ref{lem:stablebounds}, every lattice in Theorem~\ref{thm:absolute} satisfies
\begin{equation}\label{eq:attained}
\|v_{\chi_i}\|^2=1-\frac1q.
\end{equation}
The equality information in the central recursion will be used again in Section~\ref{sec:equality}; at this stage its linear part already suffices for the family bound.

\section{Endotriviality and the family bound}

At this point the two bounds for a diagonal character coincide.
Equality has two independent consequences: the norm detects a free
trace-zero lattice, and the distinguished linear coordinate limits
how many different members there can be. We prove these consequences
in that order.

\begin{proof}[Proof of endotriviality]
Fix a member $X$ of rank $r$, and put $E=\End_{\OO}(X)$ and $h=\rk_{\OO}E^D$. Equations~\eqref{eq:projectedHom} and~\eqref{eq:attained} give
\[
h-1=\frac{r^2-1}{q}.
\]
The trace map splits off the scalar identity equivariantly:
\begin{equation}\label{eq:tracesplit}
E=\OO\id_X\oplus E_0,
\qquad E_0=\{f\in E:\Tr(f)=0\},
\end{equation}
because the projection onto the first summand is $f\mapsto\Tr(f)\id_X/r$.

Scalar generation of stable endomorphisms gives a lower bound $h-1$ for the rank of the norm image in $E/\pi E$. On the split scalar summand the norm is multiplication by $q$, hence is zero after reduction. On $E_0/\pi E_0$, Lemma~\ref{lem:normrank} bounds its rank above by $(r^2-1)/q=h-1$. Equality holds. That lemma therefore identifies $E_0/\pi E_0$ with a free $kD$-module. Lift its free generators inside $E_0$. The integral lifting argument following Lemma~\ref{lem:normrank} gives a free $\OO D$-lattice $E_0$, and~\eqref{eq:tracesplit} proves the assertion.
\end{proof}

We now use the distinguished linear character in Proposition~\ref{prop:lower}. Let $W$ be the subspace supported on the $\ell$ linear irreducibles and perpendicular to their sum $\rho_{D/D'}$. Orthogonal projection onto $W$ sends $v_{\chi_i}$ to
\[
w_i=\varepsilon_i\left(e_{\lambda_i}-\frac1\ell\mathbf1\right),
\]
where $e_\lambda$ is the coordinate vector of the linear character $\lambda$ and $\mathbf1$ is the sum of all such coordinate vectors. Put $u_i=v_{\chi_i}-w_i$. Then
\begin{equation}\label{eq:residualnorm}
\|w_i\|^2=1-\frac1\ell,
\qquad
\|u_i\|^2=\frac1\ell-\frac1q.
\end{equation}

\begin{proof}[Proof of the family bound]
For distinct $i,j$, Lemma~\ref{lem:stablebounds} gives
\[
0\ge\langle v_{\chi_i},v_{\chi_j}\rangle
=\langle w_i,w_j\rangle+\langle u_i,u_j\rangle.
\]
Cauchy--Schwarz and~\eqref{eq:residualnorm} bound the absolute value of the second term by $1/\ell-1/q$.

If $\varepsilon_i=\varepsilon_j$ and $\lambda_i=\lambda_j$, the first term is $1-1/\ell$. If $\varepsilon_i=-\varepsilon_j$ and $\lambda_i\ne\lambda_j$, it is $1/\ell$. Both numbers are strictly greater than $1/\ell-1/q$: for the former, use $\ell\ge2$. Either configuration would force a positive total inner product. Thus within either sign class the labels are distinct, while every label in one sign class must equal every label in the other.

If both signs occur, choose one member of each sign. The preceding requirement forces every member to have the same label, and each sign can occur at most once. There are then at most two members. Otherwise all signs agree and the distinct labels give at most $\ell$ members. The argument includes $\ell=2$, even though a single projected vector then has two sign-label descriptions: choose any description for each member and apply the same forbidden-product test. For an infinite index set, apply the finite argument to every finite subfamily; more than $\ell$ members would contain a subfamily of size $\ell+1$.

If $\ell>2$ and $|I|>2$, mixed signs are impossible, so~\eqref{eq:linearspike} has one common sign and distinct labels. This description uses no chosen decomposition into projective summands.

Finally, because $K$ is a splitting field, each linear character has values in $K$. These roots of unity lie in $\OO^\times$, so they define rank-one lattices. Distinct such lattices have zero ordinary Hom after extension to $K$, and hence zero integral Hom. Their endomorphism rings are $\OO$, with stable quotient $\OO/q\OO$ by the trace calculation. They satisfy all hypotheses and attain the bound.
\end{proof}

The two-member exception in the common-sign assertion is genuine.
For $\ell>2$, take the trivial lattice and the augmentation kernel
$I=\ker(\OO D\to\OO)$. The sequence defining $I$ identifies it
with the first syzygy of $\OO$. Syzygy is an autoequivalence in the
integral stable category: short exact sequences of lattices split
over $\OO$, and free group lattices are both projective and
injective for these sequences (induction from $1$ is also coinduction).
It follows that $I$ has the same scalar-generated stable
endomorphisms as $\OO$. Both ranks are prime to $p$. Their ordinary
characters $1$ and $\rho_D-1$ have disjoint supports, so both
integral cross-Hom spaces already vanish before passage to stable
maps. Their distinguished linear label is the same, with opposite
signs. This pair is maximal under inclusion by the common-sign
assertion, although it has fewer than $\ell$ members.

\section{The virtual equality classification}\label{sec:equality}

We complete Theorem~\ref{thm:virtual} by determining the equality cases in Proposition~\ref{prop:lower}. The proof takes place entirely in the integral virtual-character lattice.

\begin{proof}[Proof of Theorem~\ref{thm:virtual}]
The lower bound is Proposition~\ref{prop:lower}, and the abelian equality case is Lemma~\ref{lem:variance}. Suppose that $D$ is nonabelian and that equality holds. Since $\|\chi\|^2$ is an integer,
\[
\|\chi\|^2-\frac{r^2}{q}=1-\frac1q
\quad\Longrightarrow\quad r^2\equiv1\pmod q.
\]
Adding an integral multiple of $\rho_D$ changes $r$ by a multiple of $q$ and leaves $v_\chi$ unchanged. Changing the sign of $\chi$ changes the sign of $v_\chi$ and preserves its norm.

For odd $p$, the two factors of $(r-1)(r+1)$ are relatively prime at $p$, so $r\equiv1$ or $-1\pmod q$. For $p=2$, nonabelianity implies $q\ge8$. One of $r-1,r+1$ has $2$-adic valuation one, and the other must be divisible by $q/2$. Thus the possible residues are
\[
1,\ -1,\ q/2+1,\ q/2-1\pmod q.
\]
After a sign and a regular-character translation, it is enough to consider degree $1$, and, in the dyadic case, degree $q/2-1$.

If $r=1$, the norm equation gives $\|\chi\|^2=1$. An integral coefficient vector of squared norm one is a single irreducible with sign. Its degree is one, so it is a positive linear character.

Now let $p=2$ and $r=q/2-1$. Choose $Z\le Z(D)\cap D'$ of order two, as in the proof of Proposition~\ref{prop:lower}, and put $q'=q/2$. The equality conditions in~\eqref{eq:sectorvariance} say that the two sector degrees differ by one. Write $t$ for the degree of the nontrivial sector. It is even, because every irreducible in that sector has even degree. Therefore
\[
r=2t+\eta,\qquad\eta\in\{1,-1\}.
\]
Since $q\ge8$ and $r=q/2-1\equiv-1\pmod4$, while $2t\equiv0\pmod4$, the sign is $\eta=-1$. Hence
\[
t=q/4,
\qquad r_1=q/4-1=q'/2-1.
\]
Equation~\eqref{eq:sectorproportional} now says that the nontrivial sector of $\chi$ is exactly one half of the corresponding sector of $\rho_D$. The trivial sector is an equality character of $D/Z$ with degree $q'/2-1$.

Repeat this step while the quotient remains nonabelian. Each chosen central subgroup lies in the current commutator subgroup, so the terminal abelian quotient is $D/D'$, of order $\ell$, and the terminal degree is $\ell/2-1$. The abelian equality case requires this degree to be congruent to $1$ or $-1$ modulo $\ell$.

A nonabelian $p$-group cannot have cyclic abelianization. Indeed, if $xD'$ generated $D/D'$ and $\langle x\rangle$ were proper, a maximal subgroup containing $x$ would also contain $D'$, because every maximal quotient has order $p$. It would then contain all of $D$, a contradiction. Thus in the present case $\ell\ge4$. The congruence
\[
\ell/2-1\equiv\pm1\pmod\ell
\]
forces $\ell=4$. The terminal degree is one, so the terminal character is a linear character $\lambda$.

The sectors removed during the recursion partition exactly the nonlinear irreducible labels of $D$. In each removed sector, equality assigned half the regular multiplicity. Consequently
\[
\chi=\lambda+\frac{\rho_D-\rho_{D/D'}}2
\]
in the chosen normalization.

Conversely, suppose that $p=2$, that $D$ is nonabelian, and that $\ell=4$. Every nonlinear irreducible degree is even, so the displayed half of the nonlinear regular part is an integral virtual character. Its addition to $\lambda$ has degree
\[
1+\frac{q-4}{2}=q/2-1
\]
and ordinary squared norm
\[
1+\frac{q-4}{4}=q/4.
\]
The projected squared norm is therefore
\[
\frac q4-\frac{(q/2-1)^2}{q}=1-\frac1q.
\]
A signed linear character also has this projected norm. Regular translations and overall signs preserve it, proving both directions of the classification.
\end{proof}

The two types have a simple geometric relation when $\ell=4$. For positive sign, the projected signed-linear character with label $\lambda$ is
\[
v^{\mathrm{ord}}_\lambda=\lambda-\frac1q\rho_D.
\]
Its projection to the zero-sum linear subspace is $\lambda-\rho_{D/D'}/4$, and its orthogonal remainder is
\[
u=\frac14\rho_{D/D'}-\frac1q\rho_D.
\]
The exceptional projected vector has the same linear projection and remainder $-u$. In particular, for distinct linear labels $\lambda,\mu$,
\begin{align*}
\langle v^{\mathrm{ord}}_\lambda,v^{\mathrm{ord}}_\mu\rangle
&=\langle v^{\mathrm{exc}}_\lambda,v^{\mathrm{exc}}_\mu\rangle=-\frac1q,\\
\langle v^{\mathrm{ord}}_\lambda,v^{\mathrm{exc}}_\mu\rangle
&=-\frac12+\frac1q.
\end{align*}
For the dihedral group $D$ of order eight the unique nonlinear
irreducible $\psi$ has degree two. The exceptional character is
$\lambda+\psi$, of degree three and projected squared norm
$2-9/8=7/8$. Here the exceptional vector has an integral realization,
but that fact needs more than the norm computation. Let $H$ be a
reflection subgroup and take the augmentation kernel
$X=\ker(\OO[D/H]\to\OO)$. The permutation action on the four
vertices of the square has ordinary character $1+\mu+\psi$:
the constant line and the alternating line on successive vertices
give its two linear constituents, and the remaining plane is
irreducible (a quarter-turn has opposite primitive fourth roots as
eigenvalues and a reflection exchanges the corresponding lines).
Thus $X$ has character $\mu+\psi$.

The reduction $\bar X$ is the familiar endotrivial relative syzygy
of the dihedral group; see Carlson, Mazza and Nakano
\cite[proof of Theorem~4.1, pp.~52--53]{CarlsonMazzaNakano}.
Since $3$ is a unit, trace splits
$\End_{\OO}(X)=\OO\,\mathrm{id}_X\oplus E_0$. Reduction gives the
corresponding trace decomposition of $\End_k(\bar X)$. Endotriviality
and Krull--Schmidt force $E_0/\pi E_0\cong kD$; lifting its free
generator gives $E_0\cong\OO D$. In particular the four linear
twists of $X$ realize the four exceptional labels. They also form
a sharp orthogonal family: tensoring with $X$ is an equivalence of
the integral stable category, with inverse tensoring with $X^*$,
because $X\otimes X^*\cong\OO\oplus\OO D$ and tensoring a free
group lattice with a lattice (diagonal action) stays free. Thus the
stable Hom groups between twists are those between the corresponding
linear lattices. This construction is not peculiar to order eight:
Carlson and Th\'evenaz establish endotriviality of the corresponding
relative syzygies for dihedral and semidihedral groups
\cite[constructions preceding Theorems~5.4 and~7.1]{CarlsonThevenaz2000};
Bleher, Chinburg and Soto give the integral semidihedral augmentation
kernel explicitly \cite[Proposition~4.3]{BleherChinburgSoto2019}.
These examples do not eliminate the coefficient-field issue for $Q_8$.

\subsection{Root-of-unity values and the known classification}

The minimum also has an intrinsic description in terms of character values. We include the argument to make the comparison with Robinson's work precise.

\begin{proposition}\label{prop:roots}
For an integral virtual character $\chi$ of $D$ of degree prime to $p$, equality in the projected norm bound is equivalent to $\chi(g)$ being a root of unity for every $g\ne1$.
\end{proposition}
\begin{proof}
Choose a cyclotomic field $L$ containing all values of the ordinary characters of $D$. Every eigenvalue occurring in a representation of $D$ is a root of unity of $p$-power order. At a prime of the ring of integers of $L$ above $p$, such a root reduces to $1$. Hence, for every $g\in D$,
\[
\chi(g)\equiv\chi(1)\not\equiv0
\]
at that prime. In particular, all $\chi(g)$ are nonzero algebraic integers.

Let $\Gamma=\operatorname{Gal}(L/\mathbb Q)$. For each nonzero algebraic integer $\alpha\in L$, the product of the squared absolute values of its $\Gamma$-conjugates is the square of the absolute value of its field norm, and is at least one. The arithmetic--geometric mean inequality therefore gives
\[
\frac1{|\Gamma|}\sum_{\sigma\in\Gamma}|\sigma(\alpha)|^2\ge1.
\]
A Galois automorphism acts on character values by a powering map: if it raises the relevant roots of unity to the $a$th power, then $\sigma(\chi(g))=\chi(g^a)$. Since $a$ is prime to $p$, this map permutes $D\setminus\{1\}$. Consequently
\begin{align*}
\left\|\chi-\frac rq\rho_D\right\|^2
&=\frac1q\sum_{g\ne1}|\chi(g)|^2\\
&=\frac1q\sum_{g\ne1}\frac1{|\Gamma|}
\sum_{\sigma\in\Gamma}|\sigma(\chi(g))|^2
\ge\frac{q-1}{q}.
\end{align*}
If equality holds, every one of the nonnegative averaging bounds is an equality. The norm product is one and equality in arithmetic--geometric mean forces every conjugate of every $\chi(g)$, $g\ne1$, to have absolute value one.

A nonzero algebraic integer all of whose conjugates have absolute value one is a root of unity. One elementary proof is to apply the elementary-symmetric-function bounds to its positive powers: the degrees and all coefficients of their monic minimal polynomials are bounded, so only finitely many powers can occur. Two powers are equal, proving the assertion. This is the usual Kronecker argument; compare the proof of Navarro--Robinson~\cite[Lemma~2.2]{NavarroRobinson2012}. Conversely, if every nonidentity value is a root of unity, the first displayed norm sum is exactly $(q-1)/q$.
\end{proof}

For a $p$-group in the range of Robinson's Theorem~2.3
\cite[p.~463]{Robinson2011}, the set of prime divisors has only one
element. Thus the theorem gives $\chi=\varepsilon\lambda$ away
from the identity. The difference is a multiple of $\rho_D$,
and that multiple is integral by pairing with the trivial character.
Robinson's Theorem~2.1 (pp.~461--462) also covers the abelian case
without the index-two exclusion, after a regular translation turns
a generalized character into an ordinary one. His remark following
Theorem~2.3 treats the excluded groups in part: a linear twist makes
all nonidentity values signs. It does not say those signs are
constant there. The exceptional vectors above show what that
distinction can mean. Herbig \cite[Theorem~1]{HerbigPreprint}
also records the restricted classification as background to the
distinct problem of sums of two roots of unity. These comparisons
concern virtual characters, not pairwise orthogonality over $\OO$.

\section{Relative morphisms supported in one proper subgroup}

We now prove Theorem~\ref{thm:relative}. When $Q$ is maximal, $D/Q$ is cyclic of order $p$. Its norm on the
integral $Q$-Hom lattice replaces the norm of $D$ on all
$\OO$-linear maps. Its reduction is not assumed to equal the full space of homomorphisms between the reduced $kQ$-modules.

For a subgroup $H\le D$, define the relative trace on $H$-equivariant maps by
\[
\Tr_H^D(u)=\sum_{t\in D/H}tut^{-1},
\qquad u\in\Hom_{\OO H}(X,Y),
\]
where one chooses representatives for the left cosets. The result is independent of that choice and is $D$-equivariant.

\begin{lemma}[Relative factorization and trace zero]\label{lem:tracezero}
The maps factoring through relatively $H$-projective lattices are exactly the image of $\Tr_H^D$.

More generally, let $\mathcal H$ be a nonempty collection of subgroups of $D$, and let $I_{\mathcal H}(X,X)$ be the ideal of maps through finite sums of relatively $H$-projective lattices, $H\in\mathcal H$. If $X$ has rank prime to $p$, then the quotient
\[
\End_{\OO D}(X)/I_{\mathcal H}(X,X)
\]
is scalar-generated if and only if every $D$-endomorphism of ordinary trace zero belongs to $I_{\mathcal H}(X,X)$.

If $d=\min_{H\in\mathcal H}[D:H]$ and the scalar-generation condition holds, that quotient is $\OO/d\OO$ under its scalar map.
\end{lemma}
\begin{proof}
For an $H$-equivariant map $u:X\to Y$, its relative trace factors through $\OO D\otimes_{\OO H}X$ by
\[
x\longmapsto\sum_{t\in D/H}t\otimes t^{-1}x,
\qquad t\otimes x\longmapsto t u(x).
\]
Conversely, consider maps $X\to\OO D\otimes_{\OO H}L\to Y$. The coefficient on the trivial coset of the first map is an $H$-map $a:X\to L$, and the restriction of the second map to $1\otimes L$ is an $H$-map $b:L\to Y$. Equivariance determines the other coefficients and makes the composite $\Tr_H^D(ba)$. Passing to finite sums and direct summands proves the first assertion.

For an endomorphism $u$, ordinary trace gives
\[
\Tr\bigl(\Tr_H^D(u)\bigr)=[D:H]\Tr(u).
\]
All subgroup indices are powers of $p$, so every index in the family is divisible by their minimum $d$. Hence
\begin{equation}\label{eq:familytrace}
\Tr(I_{\mathcal H}(X,X))\subseteq d\OO,
\qquad d\id_X\in I_{\mathcal H}(X,X).
\end{equation}
The second inclusion uses the relative trace of the identity from a subgroup attaining the minimum.

Put $r=\rk_{\OO}X$. If all trace-zero endomorphisms belong to the ideal, then for any $f$ the endomorphism $f-\Tr(f)\id_X/r$ belongs to it, proving scalar generation. Conversely, suppose scalar generation holds and $f$ has trace zero. Write $f=a\id_X+u$ with $u$ in the ideal. Equation~\eqref{eq:familytrace} gives $ar=-\Tr(u)\in d\OO$, so $a\in d\OO$ and $a\id_X$ is also in the ideal. Thus $f$ belongs to the ideal. Finally, the same trace argument shows that a scalar $a\id_X$ belongs to the ideal only if $d\mid a$, and~\eqref{eq:familytrace} gives the reverse inclusion. This identifies the scalar quotient.
\end{proof}

Fix a maximal subgroup $Q$. By Lemma~\ref{lem:clifford}, it is normal and $C=D/Q$ has order $p$. For the family in Theorem~\ref{thm:relative}, put
\[
M_{ij}=\Hom_{\OO Q}(X_i,X_j),\qquad
h_{ij}=\rk_{\OO}\Hom_{\OO D}(X_i,X_j),\qquad
m_{ij}=\rk_{\OO}M_{ij}.
\]
Conjugation gives an action of $C$ on $M_{ij}$, since $Q$ acts trivially on its own equivariant Hom. Its norm is $\Tr_Q^D$. The fixed lattice is the integral $D$-Hom lattice and is saturated in $M_{ij}$ by the same defining-equation argument as before.

For $i\ne j$, the vanishing hypothesis and Lemma~\ref{lem:tracezero} make the relative norm image equal to this fixed lattice. Its reduction inside $M_{ij}/\pi M_{ij}$ therefore has dimension $h_{ij}$. Lemma~\ref{lem:normrank}, now for the group $C$ of order $p$, yields
\[
h_{ij}\le\frac{m_{ij}}p\qquad(i\ne j).
\]
On the diagonal, scalar generation gives a lower bound $h_{ii}-1$ for the reduced norm rank. Before applying the upper bound, split the scalar identity by trace divided by $r_i$:
\begin{equation}\label{eq:relativesplit}
M_{ii}=\OO\id_{X_i}\oplus M_{ii,0},
\qquad M_{ii,0}=\{f\in M_{ii}:\Tr(f)=0\}.
\end{equation}
This is a $C$-equivariant splitting. The modular norm vanishes on its scalar factor, so
\[
h_{ii}-1\le\dim_k N_C(M_{ii}/\pi M_{ii})\le\frac{m_{ii}-1}{p}.
\]
The subtraction of one in this upper bound is essential, including at $p=2$.

In character notation, define the symmetric bilinear form
\[
C_Q(\chi,\psi)=\langle\chi,\psi\rangle_D
-\frac1p\langle\chi|_Q,\psi|_Q\rangle_Q.
\]
The preceding inequalities become
\begin{equation}\label{eq:relativebounds}
C_Q(\chi_i,\chi_j)\le0\quad(i\ne j),
\qquad C_Q(\chi_i,\chi_i)\le1-\frac1p.
\end{equation}
They use the reduction of the integral lattice $M_{ij}$ itself. Possible extra homomorphisms after modular reduction do not enter the argument.

\subsection{The variance on each extension fibre}

The list in Lemma~\ref{lem:clifford} diagonalizes this form into simple pieces. An orbit of size $p$ in $\Irr(Q)$ gives one induced irreducible. Its restriction has squared norm $p$, so its contribution to $C_Q$ is zero. Contributions from different orbits are orthogonal.

For a $D$-invariant irreducible $\theta$ of $Q$, write its $p$ extensions as $\psi_1,\ldots,\psi_p$. If two virtual characters have coefficients $a_1,\ldots,a_p$ and $b_1,\ldots,b_p$ on this fibre, then the contribution is
\begin{equation}\label{eq:fibreform}
\sum_{j=1}^p a_jb_j-\frac1p\left(\sum_{j=1}^p a_j\right)
\left(\sum_{j=1}^p b_j\right)
=\sum_{j=1}^p(a_j-\overline a)(b_j-\overline b).
\end{equation}
Different invariant fibres are orthogonal. Thus $C_Q$ is a sum of nonnegative variance forms on the diagonal, with the induced-orbit directions in its kernel.

A virtual character of degree prime to $p$ has a nonconstant fibre consisting of linear characters. Indeed, all induced irreducible degrees are divisible by $p$, and so are the degrees in every nonlinear extension fibre. A constant fibre of linear characters contributes a multiple of $p$ to the degree. If all linear fibres were constant, the whole degree would be divisible by $p$.

Apply this to $\chi_i$. By Lemma~\ref{lem:variance}, one nonconstant integral $p$-tuple contributes at least $1-1/p$. This consumes the entire diagonal allowance in~\eqref{eq:relativebounds}. Therefore $\chi_i$ has exactly one nonconstant invariant fibre, it is a fibre of linear characters, and its projected coefficient vector there is
\begin{equation}\label{eq:relativespike}
\varepsilon_i\left(e_{a_i}-\frac1p\mathbf1\right),
\qquad\varepsilon_i\in\{1,-1\}.
\end{equation}
Every other invariant fibre is constant, and
\begin{equation}\label{eq:relativeequality}
C_Q(\chi_i,\chi_i)=1-\frac1p.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Group the members of the family by their unique nonconstant linear fibre. In one such fibre, the form between two members is exactly the dot product of their vectors~\eqref{eq:relativespike}. Equal signs at the same coordinate give the positive value $1-1/p$; opposite signs at distinct coordinates give the positive value $1/p$. Both contradict the cross inequality in~\eqref{eq:relativebounds}.

Within a sign class the coordinates are therefore distinct. If both signs occur, every coordinate on one side must equal every coordinate on the other, so there are at most two members. Otherwise there are at most $p$ members. Since $p\ge2$, the bound per fibre is $p$ in every case. For $p=2$, changing the coordinate can interchange the two sign descriptions of one vector, but it cannot produce another allowed mutually nonpositive vector; the same calculation applies to any chosen descriptions.

All linear characters of $D$ occur in extension fibres of size $p$, so there are exactly $\ell/p$ such fibres. Summing their bounds gives $|I|\le\ell$. As before, the argument on finite subfamilies also covers an arbitrary index set.

For the lattice assertion, let $m=m_{ii}$ and $h=h_{ii}$. Equation~\eqref{eq:relativeequality} is equivalent to
\[
h-1=\frac{m-1}{p}.
\]
Both bounds for the modular norm on the trace-zero summand in~\eqref{eq:relativesplit} are therefore equal. Lemma~\ref{lem:normrank} identifies its reduction with a free $kC$-module. Lift the free generators inside $M_{ii,0}$ and use Nakayama's lemma and equal rank. This proves that $M_{ii,0}$ is free over $\OO C$, giving the stated decomposition of $\End_{\OO Q}(X_i)$.

Distinct linear character lattices have zero integral cross Hom. Their relative endomorphism quotients are $\OO/p\OO$ by Lemma~\ref{lem:tracezero}, and hence are scalar-generated. They attain the bound.

Finally, suppose that a nonempty family of allowed error subgroups lies in a proper subgroup $H<D$. Choose a maximal subgroup $Q$ containing $H$. Every relatively $L$-projective lattice for $L\le H$ is relatively $Q$-projective, by transitivity of induction and passage to direct summands. Enlarging the ideal of error maps preserves both scalar generation and vanishing cross Hom. The theorem for this $Q$ therefore gives the same family bound.
\end{proof}

The proof depends on one quotient norm, namely the norm of $D/Q$ on integral $Q$-Hom. For several incomparable maximal subgroups the error ideal is a sum of relative trace images, and the displayed single-quotient estimate does not apply. Similarly, passing to a larger group with a prime-to-$p$ action would control an invariant part of the morphism groups; vanishing of that part is not the full vanishing assumed here. The theorems above are stated at the group and subgroup scopes proved by these norm calculations.

Here is a small caution concerning the direction of the relative
vanishing hypothesis. Take $\OO=\mathbb Z_2$, $D=\langle h,t\rangle
\cong C_2\times C_2$, $Q=\langle t\rangle$, and let $X=\OO_\lambda$
where $\lambda(h)=1$, $\lambda(t)=-1$. Let $Y$ be the augmentation
ideal. Both ordinary cross-Hom spaces have rank one over $D$ and
rank two over $Q$, so $C_Q(\chi_X,\chi_Y)=0$. In the direction
$X\to Y$, the equivariant maps are generated by
$(1+h)(1-t)$, the transfer from $Q$ of $1-t$. In the reverse
direction, write the images of $(h-1,t-1,ht-1)$ under a
$Q$-equivariant map $Y\to X$ as $(x,y,y-x)$; its transfer is
$2(y-x)(0,1,1)$. The $D$-equivariant maps are all multiples of
$(0,1,1)$. Thus the two relative stable Hom spaces are zero and
$\OO/2\OO$, respectively. A symmetric character inequality cannot
replace the morphism hypotheses.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\bibliographystyle{amsplain}
{\microtypesetup{expansion=false}\raggedright\bibliography{references}}
\end{document}